\documentclass[11pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{tikz}
\usepackage{tikzpagenodes}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Divisor-Window Formula for the Euclidean Decomposition of the Multiplication Table},pdfauthor={Fr\'ed\'eric D. W. Heidenthal-K\"onig},pdflang={en}}

\newcounter{changemark}
\newcommand{\MarginInsertionGlyph}{%
  \begin{tikzpicture}[x=.78ex,y=.78ex,baseline=-.45ex]
    \node[font=\scriptsize\sffamily,inner sep=0pt,outer sep=0pt,text=black!35]
      at (0,1.08) {a};
    \draw[draw=black!35,line width=.52pt,line cap=round,line join=round]
      (-.72,.28)--(0,-.50)--(.72,.28);
  \end{tikzpicture}%
}
\newcommand{\ChangeStart}{%
  \stepcounter{changemark}%
  \tikz[remember picture,overlay]\coordinate (changestart-\arabic{changemark});%
  \begin{tikzpicture}[remember picture,overlay]
    \node[anchor=center,inner sep=0pt,font=\normalsize\ttfamily,text=black!35] at
      ([xshift=12mm]current page.west |- changestart-\arabic{changemark}) {\_};
  \end{tikzpicture}%
}
\newcommand{\ChangeEnd}{%
  \tikz[remember picture,overlay]\coordinate (changeend-\arabic{changemark});%
  \begin{tikzpicture}[remember picture,overlay]
    \node[anchor=center,inner sep=0pt,font=\normalsize\ttfamily,text=black!35] at
      ([xshift=-12mm]current page.east |- changeend-\arabic{changemark}) {\_};
  \end{tikzpicture}%
}

\title{Divisor--Window Formula for the Euclidean Decomposition of the
Multiplication Table}
\author{Fr\'ed\'eric D. W. Heidenthal-K\"onig\enspace\enspace\textit{in}\enspace\enspace D\kern0.141em I\kern0.141em A\kern0.141em L\kern0.141em O\kern0.141em G\kern0.141em U\kern0.141em E}
\date{12 March 2026}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\theoremstyle{plain}
\newtheorem{proposition}{Proposition}

\newtheorem{definition}{Definition}

\theoremstyle{remark}
\newtheorem*{EDMTcomplementremark}{Remark}
\newcommand{\ComplementStartMark}{%
  \tikz[remember picture,overlay,baseline]{%
    \coordinate (compstart) at (0,0);%
    \node[anchor=east,inner sep=0pt,text=black,font=\normalsize\bfseries]
      at ([xshift=-4mm]current page text area.west |- compstart) {\_};%
  }%
}
\newcommand{\ComplementEndMark}{%
  \tikz[remember picture,overlay,baseline]{%
    \coordinate (compend) at (0,0);%
    \node[anchor=west,inner sep=0pt,text=black,font=\normalsize\bfseries]
      at ([xshift=4mm]current page text area.east |- compend) {\_};%
  }%
}

\begin{document}
% BEGIN HISTORICAL CANON

\maketitle

\begin{tikzpicture}[remember picture,overlay]
\node[
  anchor=north west,
  align=left,
  font=\footnotesize\sffamily,
  text=black!80
] at ([xshift=10mm,yshift=-8mm]current page.north west) {
  \textit{D\'epos\'e le} 12 mars 2026. DOI de version : 10.5281/zenodo.18991382.\\
  \textit{Version canonique :} 13 septembre 2026. DOI de r\'ef\'erence : 10.5281/zenodo.22738172.\\
  30 octobre 2026. \textit{\'Etat : version canonique pr\'ecis\'ee.}\\
  22 novembre 2026. \textit{\'Etat : version canonique r\'evis\'ee.}
};
\end{tikzpicture}

\begin{tikzpicture}[remember picture,overlay]
  \node[anchor=center,inner sep=0pt] at
    ([xshift=4.5mm,yshift=-19.9mm]current page.north west) {\MarginInsertionGlyph};
\end{tikzpicture}

\begin{abstract}
In the previous note, the joint distribution arising from the Euclidean
decomposition of the multiplication table was introduced. For
\(0\le i,j<n\), every product admits a representation
\[
ij=qn+r,
\qquad
0\le q,r<n.
\]
The quantity
\[
A(n,q,r)
:=
\#\{(i,j):0\le i,j<n,\ ij=qn+r\}
\]
counts the multiplicities of the pairs \((q,r)\). Here we give a
closed formula for these cell counts. Apart from the zero-product cell, each
entry is shown to equal the number of divisors of \(qn+r\) lying in the
interval \((q,n)\), revealing the array as a moving divisor window across the
integers.
\end{abstract}

\section{Introduction}

Let \(n\ge1\) be fixed. Every product in the \(n\times n\) multiplication
table admits\\
Euclidean decomposition
\[
ij=qn+r,
\qquad
0\le r<n.
\]
Since
\[
0\le ij\le(n-1)^2<n^2,
\]
the quotient also satisfies
\[
0\le q<n.
\]
This induces the joint distribution
\[
A(n,q,r)
:=
\#\{(i,j):0\le i,j<n,\ ij=qn+r\},
\qquad
0\le q,r<n.
\]

The array \(A(n,q,r)\) records how often each quotient--remainder pair occurs
when all products \(ij\) are decomposed modulo \(n\). This object was
introduced in \textit{Euclidean Decomposition of the Multiplication Table}~\cite{EDMT}.
In the present note we derive a direct arithmetic formula for its entries.

\section{Main theorem}

\begin{theorem}[Divisor--window formula]
Let
\[
A(n,q,r)
:=
\#\{(i,j):0\le i,j<n,\ ij=qn+r\},
\qquad
0\le q,r<n.
\]
Then
\[
A(n,q,r)
=
\begin{cases}
2n-1,
&
(q,r)=(0,0),
\\[6pt]
\#\{d\mid(qn+r):q<d<n\},
&
qn+r>0.
\end{cases}
\]
\end{theorem}

\begin{proof}
Let
\[
m:=qn+r.
\]
If \(m=0\), then \(ij=0\) holds exactly when \(i=0\) or \(j=0\).
There are \(n\) pairs with \(i=0\) and \(n\) pairs with \(j=0\), with
\((0,0)\) counted twice. Hence
\[
A(n,0,0)=2n-1.
\]

Now assume that \(m>0\). Every solution of
\[
ij=m
\]
must then satisfy
\[
1\le i,j<n.
\]

We first show that both factors exceed \(q\). Suppose that \(i\le q\). Since
\(j\le n-1\), one has
\[
ij\le q(n-1)=qn-q.
\]
If \(q\ge1\), then
\[
m=qn+r\ge qn,
\]
and therefore
\[
ij\le qn-q<qn\le m,
\]
a contradiction.
If \(q=0\), then \(i\le q\) implies \(i=0\), again impossible because
\(m>0\). Thus
\[
i>q.
\]
By symmetry,
\[
j>q.
\]
Consequently, every ordered solution \((i,j)\) of \(ij=m\) satisfies
\[
q<i<n,
\qquad
q<j<n.
\]

Now let \(d\mid m\) satisfy
\[
q<d<n,
\]
and put
\[
e:=\frac{m}{d}.
\]
Since \(d\ge q+1\) and
\[
m=qn+r<n(q+1),
\]
one has
\[
e
=
\frac{m}{d}
\le
\frac{m}{q+1}
<
n.
\]
It remains to show that \(e>q\). If \(q=0\), this follows from \(e\ge1\).
Suppose therefore that \(q\ge1\). If \(e\le q\), then, since \(d<n\),
\[
m=de\le q(n-1)<qn\le m,
\]
which is impossible. Hence
\[
q<e<n.
\]

Define
\[
(i,j)\longmapsto i.
\]
This maps every ordered solution \((i,j)\) of \(ij=m\) with
\(0<i,j<n\) to a divisor \(d\mid m\) satisfying
\[
q<d<n.
\]
Conversely, every divisor \(d\mid m\) in this interval determines the valid
ordered solution
\[
\left(d,\frac{m}{d}\right),
\]
because both factors lie strictly between \(q\) and \(n\).
The correspondence is bijective. Therefore
\[
A(n,q,r)
=
\#\{d\mid(qn+r):q<d<n\}.
\]
\end{proof}

\ChangeStart
\noindent\textit{Equivalent forms of the divisor window.}
Let \(m=qn+r>0\), and let \(\tau(m)\) denote the number of positive divisors of \(m\). Then
\[
A(n,q,r)
=
\tau(m)-2\#\{d\mid m:d\le q\},
\]
and equivalently
\[
A(n,q,r)
=
2\#\{d\mid m:q<d<\sqrt m\}
+
\mathbf 1_{\{m\text{ is a perfect square}\}}.
\]

Indeed, the positive divisors of \(m\) split into \(d\le q\), \(q<d<n\), and \(d\ge n\). Complementary division \(d\mapsto m/d\) exchanges the first and third sets: for \(q=0\) both are empty; if \(d\le q\) with \(q\ge1\), then \(m/d\ge m/q\ge n\); conversely, if \(d\ge n\), then \(m/d\le m/n<q+1\), hence the positive integer \(m/d\le q\). The middle set is the divisor window, giving the first identity. Within that window, the same involution pairs divisors below and above \(\sqrt m\). Its only possible fixed point is \(\sqrt m\), which lies in the window exactly when \(m\) is a square: \(m<n^2\) gives \(\sqrt m<n\), while \(q\le m/n<\sqrt m\). This gives the second identity.\ChangeEnd

\section{Immediate consequences}

\begin{corollary}
For \(1\le r<n\),
\[
A(n,0,r)=\tau(r),
\]
where \(\tau\) denotes the number of positive divisors.
\end{corollary}

\begin{proof}
When \(q=0\), one has
\[
m=r<n.
\]
Every positive divisor \(d\) of \(r\) therefore satisfies
\[
0<d<n.
\]
The divisor--window formula gives
\[
A(n,0,r)
=
\#\{d\mid r:0<d<n\}
=
\tau(r).
\]
\end{proof}

\noindent
Define the support indicator by
\[
S(n,q,r)
:=
\begin{cases}
1, & A(n,q,r)>0,\\
0, & A(n,q,r)=0.
\end{cases}
\]

\ChangeStart
For \(k=qn+r\), this is the support indicator associated with the product
\(k\) in \emph{Euclidean Decomposition of the Multiplication Table}~\cite{EDMT},
here written in quotient--remainder coordinates.\ChangeEnd

\ChangeStart
\begin{corollary}[The quotient row \(q=1\)]
For every \(n\ge2\) and \(0\le r<n\),
\[
A(n,1,r)=\tau(n+r)-2.
\]
Consequently,
\[
S(n,1,r)=0
\quad\Longleftrightarrow\quad
n+r\text{ is prime},
\]
and
\[
\sum_{r=0}^{n-1}S(n,1,r)
=
n-\pi(2n-1)+\pi(n-1),
\]
where \(\pi(x)\) is the number of primes not exceeding \(x\).
\end{corollary}

\begin{proof}
Put \(m=n+r\).  The divisor--window formula gives
\[
A(n,1,r)=\#\{d\mid m:1<d<n\}.
\]
Because \(n\le m<2n\), the divisors excluded from this window are exactly
\(1\) and \(m\): if a divisor \(d\ge n\), then \(m/d<2\), so its
complementary divisor is \(1\) and hence \(d=m\).  Therefore
\[
A(n,1,r)=\tau(m)-2=\tau(n+r)-2.
\]
Since \(m\ge2\), this multiplicity vanishes exactly when \(m\) is prime.
The unsupported cells in the row are consequently the primes in
\([n,2n-1]\), of which there are
\[
\pi(2n-1)-\pi(n-1).
\]
Subtracting from the \(n\) cells of the row gives the support count.
\end{proof}
\ChangeEnd

\begin{corollary}[Support criterion]
One has
\[
S(n,q,r)=1
\]
if and only if either
\[
(q,r)=(0,0),
\]
or \(qn+r>0\) and there exists a divisor \(d\mid(qn+r)\) satisfying
\[
q<d<n.
\]
\end{corollary}

\begin{proof}
At the zero cell,
\[
A(n,0,0)=2n-1>0,
\]
and hence
\[
S(n,0,0)=1.
\]

For \(qn+r>0\), the divisor--window formula gives
\[
A(n,q,r)
=
\#\{d\mid(qn+r):q<d<n\}.
\]
Therefore
\[
S(n,q,r)=1
\]
exactly when this divisor set is nonempty.
\end{proof}

\ChangeStart
For \(m\ge1\), define the lower central divisor by
\[
d_-(m)
:=
\max\{d:d\mid m,\ d\le\sqrt m\}.
\]

\begin{corollary}[Support through the central divisor]
Let
\[
m=qn+r>0,
\qquad
0\le q,r<n.
\]
Then
\[
S(n,q,r)=1
\quad\Longleftrightarrow\quad
q<d_-(m).
\]
\end{corollary}

\begin{proof}
If the cell is supported, the divisor window contains a divisor \(d\) with
\(q<d<n\), and complementary division places \(m/d\) in the same window.
At least one of \(d\) and \(m/d\) lies in \((q,\sqrt m]\). Hence
\[
d_-(m)>q.
\]
Conversely, if \(d_-(m)>q\), then
\[
q<d_-(m)\le\sqrt m<n,
\]
because \(m<n^2\).  Thus \(d_-(m)\) lies in the divisor window, and the
cell is supported.
\end{proof}
\ChangeEnd

\begin{remark}
The divisor--window formula determines multiplicity, not merely support.
For \(qn+r>0\),
\[
A(n,q,r)
=
\#\{d\mid(qn+r):q<d<n\},
\]
whereas
\[
S(n,q,r)
=
\mathbf 1_{\{A(n,q,r)>0\}}.
\]
Thus the multiplicity array records exactly how many divisors lie in the
window, while the support records only whether the window contains at least
one divisor. The support is the yes--no shadow of the divisor window.

\begin{center}
\textit{Multiplicity counts the window; support records whether it opens.}
\end{center}
\end{remark}

\noindent
Thus each cell with \(qn+r>0\) has multiplicity equal to the number of
divisors of \(qn+r\) contained in the interval
\[
(q,n).
\]
Consequently, the array \(A(n,q,r)\) may be interpreted as a
\emph{moving divisor window} across the integers \(qn+r\).

\begin{corollary}[Complementary pairing and parity]
Let
\[
m=qn+r>0.
\]
The divisor window
\[
\{d\mid m:q<d<n\}
\]
is invariant under complementary division
\[
d\longmapsto\frac{m}{d}.
\]
Consequently,
\[
A(n,q,r)\equiv1\pmod2
\]
if and only if \(m=qn+r\) is a perfect square.
\end{corollary}

\begin{proof}
The proof of the divisor--window formula shows that
\[
q<d<n
\quad\Longrightarrow\quad
q<\frac{m}{d}<n.
\]
Thus
\[
d\longmapsto\frac{m}{d}
\]
is an involution of the divisor window.
Every nonfixed divisor therefore occurs in a complementary pair. A fixed
point exists exactly when
\[
d=\frac{m}{d},
\]
that is, when
\[
m=d^2.
\]
If \(m\) is a perfect square, then
\[
\sqrt m<n
\]
because \(m<n^2\), while
\[
q
\le
\frac{m}{n}
<
\sqrt m.
\]
Hence \(\sqrt m\) itself lies in the divisor window and is its unique fixed
point.
Therefore the divisor window has odd cardinality exactly when \(m\) is a
perfect square.
\end{proof}

\noindent
Since
\[
A(n,0,0)=2n-1
\]
is also odd, the same parity statement extends to the zero cell, with
\[
0=0^2.
\]
Equivalently, for all \(0\le q,r<n\),
\[
A(n,q,r)
\equiv
\#\{i:0\le i<n,\ i^2=qn+r\}
\pmod2.
\]
Thus, apart from the zero-product cell, the Euclidean multiplicity array may
be understood as a \emph{moving divisor window} across the integers: its cardinality
gives multiplicity, its nonemptiness gives support, and complementary pairing
within the window determines parity.

% END HISTORICAL CANON

\clearpage
% Preserve the complement's independent page and September statement ledger.
\setcounter{page}{1}
\setcounter{theorem}{1}
\setcounter{corollary}{3}
\let\remark\EDMTcomplementremark
\let\endremark\endEDMTcomplementremark
% BEGIN HISTORICAL COMPLEMENT

\begin{tikzpicture}[remember picture,overlay]
\node[
  anchor=north west,
  align=left,
  font=\footnotesize\sffamily,
  text=black!80
] at ([xshift=10mm,yshift=-8mm]current page.north west) {
  \textit{Source :} 13 septembre 2026. DOI de r\'ef\'erence : \href{https://doi.org/10.5281/zenodo.22738172}{10.5281/zenodo.22738172}.\\
  30 octobre 2026. \textit{Compl\'ement au canon.}
};
\end{tikzpicture}

\begin{proposition}[Exact multiplicity in row \(q=1\)]
\ComplementStartMark{}For every \(n\ge2\) and \(0\le r<n\),
\[
A(n,1,r)=\tau(n+r)-2.
\]
\end{proposition}

\begin{proof}
Put \(m=n+r\). The divisor--window theorem gives
\[
A(n,1,r)=\#\{d\mid m:1<d<n\}.
\]
Since \(n\le m<2n\), the divisors excluded from this window are exactly the complementary pair \(1,m\). Hence
\[
A(n,1,r)=\tau(m)-2=\tau(n+r)-2.
\]
\end{proof}

\begin{corollary}[Prime criterion in row \(q=1\)]
For every \(n\ge2\) and \(0\le r<n\),
\[
A(n,1,r)=0
\qquad\Longleftrightarrow\qquad
n+r\ \text{is prime}.
\]
Equivalently,
\[
S(n,1,r)=0
\qquad\Longleftrightarrow\qquad
n+r\ \text{is prime}.
\]
\end{corollary}

\begin{proof}
Because \(n+r\ge2\), one has \(\tau(n+r)=2\) exactly when \(n+r\) is prime. Apply the preceding proposition.
\end{proof}

\begin{corollary}[Prime-counting identity for row-one support]
For every \(n\ge2\),
\[
\sum_{r=0}^{n-1}S(n,1,r)
=
n-\pi(2n-1)+\pi(n-1),
\]
where \(\pi(x)\) denotes the number of primes not exceeding \(x\).
\end{corollary}

\begin{proof}
The row \(q=1\) represents exactly the integers
\[
n,n+1,\ldots,2n-1.
\]
By the preceding corollary, its unsupported cells correspond exactly to the primes in this interval. Their number is
\[
\pi(2n-1)-\pi(n-1).
\]
Subtracting from the \(n\) cells in the row gives the result.
\end{proof}

\section*{Support through the central divisor}

\begin{definition}
For \(m\ge1\), define
\[
d_-(m)
:=
\max\{d:d\mid m,\ d\le\sqrt m\}.
\]
\end{definition}

\begin{theorem}[One-divisor support criterion]
Let
\[
m=qn+r>0,
\qquad
0\le q,r<n.
\]
Then
\[
S(n,q,r)=1
\qquad\Longleftrightarrow\qquad
q<d_-(m).
\]
\end{theorem}

\begin{proof}
Suppose first that \(S(n,q,r)=1\). Then the divisor window contains a divisor \(d\) with
\[
q<d<n.
\]
By complementary pairing, \(m/d\) also lies in the same window. At least one of \(d\) and \(m/d\) is at most \(\sqrt m\). Hence there is a divisor of \(m\), not exceeding \(\sqrt m\), which is larger than \(q\). By maximality,
\[
d_-(m)>q.
\]

Conversely, suppose \(d_-(m)>q\). Since \(m<n^2\),
\[
d_-(m)\le\sqrt m<n.
\]
Thus
\[
q<d_-(m)<n,
\]
so \(d_-(m)\) lies in the divisor window. Therefore \(A(n,q,r)>0\), and hence \(S(n,q,r)=1\).
\end{proof}

\begin{remark}
The support of a positive cell can therefore be decided by a single distinguished divisor: the largest divisor of its represented integer not exceeding the square root.
\end{remark}

\section*{Stabilization of the upper quotient rows}

\begin{theorem}[Sharp stabilization threshold]
Fix an integer \(k\ge2\), and set
\[
N_k
:=
\left\lfloor\frac{(k+1)^2}{4}\right\rfloor+1.
\]
Then for every integer \(n\ge N_k\) and every \(0\le r<n\),
\[
A(n,n-k,r)
=
\#\{(a,b)\in\mathbb Z_{>0}^2:a+b=k,\ ab=r\}.
\]
Moreover, \(N_k\) is the smallest integer \(N\) for which this row identity holds for every \(n\ge N\).
\end{theorem}

\begin{proof}
Put
\[
T:=\left\lfloor\frac{(k+1)^2}{4}\right\rfloor,
\]
so \(N_k=T+1\). For \(n\ge N_k\),
\[
n>\frac{(k+1)^2}{4}.
\]
Also \(T\ge k\) for \(k\ge2\), hence \(n\ge k+1\) and
\[
q:=n-k\ge1.
\]

Let \((i,j)\) be a witness in quotient row \(q=n-k\). The divisor--window theorem implies
\[
n-k<i,j<n.
\]
Write
\[
i=n-a,
\qquad
j=n-b,
\]
with
\[
1\le a,b\le k-1.
\]
Then
\[
\left\lfloor\frac{ij}{n}\right\rfloor
=
n-a-b+\left\lfloor\frac{ab}{n}\right\rfloor.
\]
Set \(s=a+b\).

If \(s<k\), then
\[
\left\lfloor\frac{ij}{n}\right\rfloor>n-k.
\]
If \(s=k\), then
\[
0<ab\le\frac{k^2}{4}<\frac{(k+1)^2}{4}<n,
\]
so \(\lfloor ab/n\rfloor=0\), and the quotient is exactly \(n-k\), with remainder \(ab\).

Now suppose \(s=k+h>k\). Since \(a,b\le k-1\), one has \(1\le h\le k-2\). By the arithmetic--geometric mean inequality,
\[
ab\le\frac{(k+h)^2}{4}.
\]
The identity
\[
h(k+1)^2-(k+h)^2=(h-1)(k^2-h)\ge0
\]
gives
\[
\frac{(k+h)^2}{4}
\le
h\frac{(k+1)^2}{4}
<hn.
\]
Therefore
\[
\left\lfloor\frac{ab}{n}\right\rfloor\le h-1,
\]
and hence
\[
\left\lfloor\frac{ij}{n}\right\rfloor
\le
n-(k+h)+(h-1)
=
n-k-1.
\]
Thus the quotient equals \(n-k\) if and only if \(a+b=k\), and in that case the remainder is \(ab\). The change of variables
\[
(i,j)\longleftrightarrow(a,b)
\]
is bijective, proving the row formula.

It remains to prove optimality. Suppose first that \(k\ge3\) and take
\[
n=T=N_k-1.
\]
Let
\[
a=\left\lfloor\frac{k+1}{2}\right\rfloor,
\qquad
b=\left\lceil\frac{k+1}{2}\right\rceil.
\]
Then
\[
a+b=k+1,
\qquad
ab=T=n.
\]
With \(i=n-a\) and \(j=n-b\),
\[
ij
=
(n-a)(n-b)
=
n^2-n(k+1)+ab
=
n(n-k).
\]
Hence row \(q=n-k\) contains an additional witness at remainder \(0\), whereas the stabilized formula has no contribution there because \(ab>0\) whenever \(a,b\in\mathbb Z_{>0}\) and \(a+b=k\). Thus the identity fails at \(n=N_k-1\).

For \(k=2\), one has \(N_2=3\). At \(n=2\), the proposed stable row is \(q=0\), but
\[
A(2,0,0)=3,
\]
whereas the right-hand side at \(r=0\) is \(0\). Hence the threshold is again optimal.
\end{proof}

\begin{corollary}[Structure of a stabilized upper row]
Fix \(k\ge2\) and \(n\ge N_k\). Then row \(q=n-k\) has total multiplicity
\[
k-1,
\]
and exactly
\[
\left\lfloor\frac{k}{2}\right\rfloor
\]
occupied cells. Their remainder coordinates are
\[
r=a(k-a),
\qquad
1\le a\le\left\lfloor\frac{k}{2}\right\rfloor.
\]
Each occupied cell has multiplicity \(2\), except when \(k\) is even: the central cell
\[
r=\left(\frac{k}{2}\right)^2
\]
has multiplicity \(1\).
\end{corollary}

\begin{proof}
The stabilized theorem parametrizes the row by the \(k-1\) ordered positive pairs
\[
(a,k-a),
\qquad
1\le a\le k-1.
\]
Hence the total multiplicity is \(k-1\).

The function
\[
a\longmapsto a(k-a)
\]
is symmetric under \(a\leftrightarrow k-a\) and strictly increasing for integral
\[
1\le a\le\left\lfloor\frac{k}{2}\right\rfloor.
\]
Indeed,
\[
(a+1)(k-a-1)-a(k-a)=k-2a-1>0
\]
for every nonterminal index in this range. Thus the distinct supported remainders are exactly the stated \(\lfloor k/2\rfloor\) values. Each is represented by the transposed pair \((a,k-a)\) and \((k-a,a)\), except when \(a=k/2\), which occurs only for even \(k\) and yields one diagonal pair.
\end{proof}

\begin{remark}
The first stabilized rows are therefore:
\[
\begin{array}{c|c|l}
k & N_k & \text{supported cells in row }q=n-k\\
\hline
2 & 3 & r=1\text{ with multiplicity }1\\
3 & 5 & r=2\text{ with multiplicity }2\\
4 & 7 & r=3\text{ with multiplicity }2;\ r=4\text{ with multiplicity }1\\
5 & 10 & r=4,6\text{, both with multiplicity }2
\end{array}
\]
\ComplementEndMark
\end{remark}

% END HISTORICAL COMPLEMENT

% NEW MATERIAL -- separately dated; historical content above is unchanged.
\clearpage
\section*{Bibliographical note}
\noindent\textit{18 December 2026.}

The preceding canonical revision and the \emph{Compl\'ement au canon}
retain their respective texts and statement numbering. The complement
continues the statement counters of the 13 September canonical source.
Its row-one and central-divisor results also occur in the later
canonical revision.

\subsection*{Divisor data and support}

The master array, introduced in \emph{Euclidean Decomposition of the
Multiplication Table}~\cite{opening}, has its flattened multiplicities in
A399086~\cite{a399086} and its zero-remainder slice in
A393746~\cite{a393746}. The ordered divisor lists furnishing the windows
are A027750~\cite{a027750}; their lengths are the divisor counts
\(\tau(m)\) in A000005~\cite{a000005}. The parity criterion selects the
squares (A000290~\cite{a000290}), including zero.

The lower central divisor \(d_-(m)\) is A033676~\cite{a033676}; the
complementary upper central divisor \(d_+(m)=m/d_-(m)\) is
A033677~\cite{a033677}. For \(m=qn+r>0\),
\[
 S(n,q,r)=1\quad\Longleftrightarrow\quad
 q<d_-(m)\quad\Longleftrightarrow\quad d_+(m)<n.
\]
The last condition expresses the smallest positive-table order
admitting \(m\). The positive support triangle A394016~\cite{a394016}
therefore records \(S(n,q,r)\) at row \(n-1\) and entry \(m\), for
\(1\le m\le(n-1)^2\); zero is supported separately. The geometry
and distinct-product interpretation are developed in \emph{The Support
of the Euclidean Decomposition of the Multiplication Table}~\cite{support}.

\subsection*{Row-one support and stabilized rows}

Write \(\chi_{\mathbb P}(m)\) for the prime indicator
(A010051~\cite{a010051}) and \(\pi(m)\) for the prime-counting
function (A000720~\cite{a000720}). The row-one identities become
\[
 S(n,1,r)=1-\chi_{\mathbb P}(n+r),\qquad
 \sum_r S(n,1,r)=n-\operatorname{A060715}(n)-\chi_{\mathbb P}(n),
 \quad n\ge2,
\]
where A060715~\cite{a060715} counts primes strictly between \(n\)
and \(2n\). The endpoint \(n\) is included in the zero-based row's
prime test.

The sharp stabilization threshold of Theorem~3 in the complement is
\[
 N_k=1+\operatorname{A002620}(k+1),\qquad k\ge2,
\]
where A002620~\cite{a002620} is the quarter-square sequence. For
\(n\ge N_k\), the total multiplicity of row \(n-k\) in
A393470~\cite{a393470} is \(k-1\), and its support size is
\(\lfloor k/2\rfloor\), A004526~\cite{a004526}. The multiset of
remainders \(a(k-a)\), \(1\le a<k\), is the antidiagonal of the
positive multiplication table at index sum \(k\) (the \((k-1)\)-st
row of A003991~\cite{a003991}).

\clearpage
\subsection*{Positive-indexed comparison}

For comparison, write \(T_+(n,q)\) for the distinct-product quotient
counts in the positive \(n\times n\) table, A398209~\cite{a398209}.
For \(1\le q<n\), passing from zero-based factors to positive factors
adds the product \(qn\) to the row's support if it is not already there:
\[
 T_+(n,q)=\sum_r S(n,q,r)+1-S(n,q,0).
\]
Indeed, positive products of the zero-based table are unchanged, and
the additional positive products are multiples of \(n\). In particular,
\[
 T_+(n,1)=n-\operatorname{A060715}(n),\qquad
 T_+(n,n-k)=1+\left\lfloor\frac{k}{2}\right\rfloor
 =\operatorname{A008619}(k)\quad(n\ge N_k),
\]
with A008619~\cite{a008619} counting partitions into at most two parts.

\subsection*{Divisors in intervals}

For \(1\le q\le n-2\), define \(H(x;y,z)\) to be the number of
positive integers \(m\le x\) having a divisor in \((y,z]\), and
\(H_j(x;y,z)\) to count those with exactly \(j\) such divisors
(\(j\ge1\)), as in Ford~\cite{ford2008}. The divisor-window formula
then gives the exact relations
\begin{align*}
 \sum_{r=0}^{n-1}S(n,q,r)
 &=H((q+1)n-1;q,n-1)-H(qn-1;q,n-1),\\
 \#\{0\le r<n:A(n,q,r)=j\}
 &=H_j((q+1)n-1;q,n-1)-H_j(qn-1;q,n-1).
\end{align*}
The window endpoints are fixed within each quotient row and move with
the row index. These identities relate the row support and multiplicity
histograms to the classical distribution of divisors in intervals.

\end{document}